\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,mathrsfs,microtype}
\usepackage[margin=1.13in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Yan-cheng Lin},pdfdisplaydoctitle=true,pdftitle={The lattice of rainbow bases in a matroid and a polynomial bound for repeated decompositions}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Rainbow bases and repeated decompositions]{The lattice of rainbow bases in a matroid and a polynomial bound for repeated decompositions}
\author{Yan-cheng Lin}
\address{Anhui University of Chinese Medicine, China (present affiliation)}
\email{lin522026298@outlook.com}
\urladdr{https://orcid.org/0009-0000-8474-1268}
\date{December 13, 2026}
\begin{document}
\begin{abstract}
Let the ground set of a matroid of rank \(n\) be partitioned into \(n\)
bases, regarded as colours. We determine the integer lattice generated
by the incidence vectors of the rainbow bases. Its defining equations
record the colour sums and the ranks of the connected components.
For every integer \(k\ge 2n^5\), the multiset consisting of \(k\)
copies of each element can be partitioned into \(kn\) rainbow bases.
The main step is a contraction argument that finds two rainbow bases
differing in just one colour across a prescribed cut of that colour.
Such pairs permit an exact correction after rounding a fractional
decomposition.
\end{abstract}
\maketitle

\section{Introduction}

Give each of \(n\) disjoint bases of a matroid of rank \(n\) its own colour.
Rota's basis conjecture asks for a second partition into bases, this
time using each colour once in every basis. What changes if one may
take several copies of every element?

The fractional answer is immediate from matroid intersection.
It gives an integral answer for multiples of some denominator.
It leaves two questions. Can an arithmetic obstruction exclude infinitely
many multiplicities? If the answer is negative, how many copies are
enough? We give a uniform polynomial bound for all finite matroids.

Let \(M\) be a matroid of rank \(n\ge1\) on
\(E=B_1\sqcup\cdots\sqcup B_n\), where the \(B_i\) are bases.
Overlapping input bases can be treated by replacing occurrences with
distinct parallel elements and restricting to those elements.
Write \(\mathcal R\) for the set of bases \(R\) with
\(|R\cap B_i|=1\) for every \(i\). For \(z\in\mathbb Z^E\) put
\(z(S)=\sum_{e\in S}z_e\), and write \(\mathbf 1_S\) for the incidence
vector of \(S\).

\begin{theorem}\label{t:lattice}
The lattice generated by the vectors \(\mathbf 1_R\) for \(R\in\mathcal R\)
is precisely the set of \(z\in\mathbb Z^E\) such that, for some
\(d\in\mathbb Z\),
\[
 z(B_i)=d\quad(1\le i\le n),\qquad
 z(C)=d\,r(C)\quad\text{for each connected component } C\text{ of }M.
\]
In particular this lattice is saturated and contains \(\mathbf 1_E\).
\end{theorem}

\begin{theorem}\label{t:k}
For every integer \(k\ge 2n^5\), the vector \(k\mathbf 1_E\) is a sum
of \(kn\) incidence vectors of rainbow bases, with repetitions allowed.
\end{theorem}

In the second theorem all copies retain their original colours.
To distinguish the copies of an element it suffices to assign them
bijectively to its occurrences in the sum.

Hernandez~\cite[Theorems 1.1 and 1.3]{H} established the lattice
description and eventual decomposability for vector configurations over
any field. Remark 2.3 of that paper discusses the possible residual
\(2\)-group in the matroid case. Theorem~\ref{t:lattice} removes that
possibility. For vector spaces in characteristic zero, Ercan~\cite{E}
obtains the much smaller threshold \(\lceil n/2\rceil\) and an online
placement theorem. Montgomery and Sauermann~\cite{MS} prove asymptotically
sharp packing and covering results for the original single copy.
The argument here uses only matroid rank and finite-dimensional convexity.

The distinction between the two theorems is visible in the identity
\(\mathbf 1_{S+e}-\mathbf 1_{S+f}=\mathbf 1_{\{e\}}-\mathbf 1_{\{f\}}\).
For lattice membership we can use the identity in either direction.
For a decomposition we must have a copy of the basis to be removed.
We will set aside a small collection of pairs before rounding and
use them to correct the error one colour at a time.

\section{Exchange within a colour}

For a fixed \(i\) form a graph \(G_i\) on \(B_i\). Join \(e\) to \(f\)
if some set \(S\) choosing one element of each other colour makes
both \(S+e\) and \(S+f\) bases. Here \(S+e\) means \(S\cup\{e\}\).
The same set \(S\) must work for both ends of the edge.

\begin{lemma}\label{l:edge}
If a bipartition \(B_i=P\sqcup Q\) splits \(B_i\cap C\) for some
component \(C\), then \(G_i\) has an edge between \(P\) and \(Q\).
\end{lemma}
\begin{proof}
Some element \(x\) lies outside both \(\operatorname{cl}(P)\) and
\(\operatorname{cl}(Q)\). Indeed, if the two closures covered \(E\),
their ranks would sum to \(n\). They would be disjoint by submodularity
and the absence of loops. They would give a direct sum decomposition,
contrary to the choice of the cut.

Take \(x\) as the representative of its colour and contract it.
In the resulting matroid, \(P\) and \(Q\) still span jointly,
and their ranks sum to one more than the rank of the matroid.
We preserve this surplus of at least one while contracting one
representative of each unused colour other than \(i\).

More precisely, let the current rank be \(s\ge2\) and put
\(\delta=r(P)+r(Q)-s\), with ranks in the current contraction.
The unused colour under consideration spans this contraction.
If \(\delta\ge2\), contract any nonloop of that colour. The two ranks
drop by at most one each and the ambient rank drops by one.
If \(\delta=1\), submodularity gives
\[
 r\bigl(\operatorname{cl}(P)\cap\operatorname{cl}(Q)\bigr)\le1<s.
\]
Choose a representative outside the intersection. It is a nonloop
and at most one of \(r(P),r(Q)\) drops on contraction. In either
case the two sets still span jointly and the surplus is positive.

At rank one, both \(P\) and \(Q\) must have rank one. Choose a
nonloop from each. Together with the common set of contracted
elements these choices witness the required edge.
\end{proof}

\begin{corollary}\label{c:comp}
The connected components of \(G_i\) are the sets \(B_i\cap C\) as
\(C\) runs over the components of \(M\).
\end{corollary}
\begin{proof}
Every basis takes \(r(C)\) elements in \(C\), so an exchange cannot
cross components of \(M\). A proper nonempty connected component inside
\(B_i\cap C\) would contradict Lemma~\ref{l:edge} applied to the cut
separating it from the rest of \(B_i\).
\end{proof}

\section{The integer lattice}

Call the set \(B_i\cap C\) a cell. Each such cell is a basis of
\(M|C\). We first decide how many elements of each colour are to be
chosen in each component, before specifying the elements themselves.

\begin{lemma}\label{l:table}
Let \(m_{iC}\) be nonnegative integers with row sums \(d\) and
column sums \(d r(C)\). There exist \(d\) rainbow bases, counted
with repetitions, whose total numbers in the cells are \(m_{iC}\).
\end{lemma}
\begin{proof}
The case \(d=0\) is empty. Join colour \(i\) to component \(C\) by
\(m_{iC}\) edges, then split vertex \(C\) into \(r(C)\) vertices of
degree \(d\), distributing incident edges arbitrarily. The resulting
\(d\)-regular bipartite multigraph has a decomposition into perfect
matchings by Hall's theorem. Each matching assigns \(r(C)\) distinct
colours to \(C\). From their cells choose independent elements
successively. At each step the next cell spans \(C\), and fewer than
\(r(C)\) elements have been chosen there. Combining over the components
gives one rainbow basis per matching.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:lattice}]
Each generator satisfies the equations with \(d=1\). For the converse
project a vector to its matrix of cell sums. Inside a cell, the
difference of any two unit vectors is an integer combination of
differences of rainbow bases, by a path in Corollary~\ref{c:comp}.
Thus the kernel of the projection is in the lattice.

A rainbow basis exists by choosing one element of each colour greedily.
Subtract \(d\) copies of its vector from \(z\). The projected matrix
now has zero row and column sums. Such matrices are generated over
\(\mathbb Z\) by the rectangular moves
\[
 E_{iC}+E_{jD}-E_{iD}-E_{jC},
\]
where \(E_{iC}\) is a matrix unit. Indeed we can eliminate all
entries outside a fixed row and column using rectangles through
that row and column. For distinct \(C,D\) assign \(i\) to \(C\)
and \(j\) to \(D\), filling all other component quotas arbitrarily.
Swapping these two assignments gives another feasible table.
Lemma~\ref{l:table} with \(d=1\) lifts their difference to the desired
move. This proves equality.

The equations become homogeneous integral equations in \(z\) after
substituting \(d=z(B_1)\), proving saturation. For \(\mathbf 1_E\)
take \(d=n\).
\end{proof}

\section{Reserving exchanges before rounding}

Let \(P(M)\) denote the convex hull of basis vectors. We use the
rank-inequality description of this polytope and Edmonds' matroid
intersection theorem in its polyhedral form~\cite{Sch}. In particular
the intersection of \(P(M)\) with the partition matroid base polytope
given by our colours is the convex hull of the rainbow basis vectors.

\begin{proof}[Proof of Theorem~\ref{t:k}]
The case \(n=1\) is immediate. Set \(w=\mathbf 1_E\), so that \(w/n\)
is the average of the original basis vectors. Consider the smallest
face \(F\) of \(P(M)\) containing \(w/n\). This face is itself the
base polytope of a matroid \(M_0\) on \(E\). To see this, expose the
face by a linear functional. The greedy algorithm maximizes the
functional by taking full rank on each initial union of weight levels
in decreasing order. The corresponding bases are exactly the bases of
the direct sum of the successive restriction-contraction minors.
Each \(B_i\) maximizes the functional since their average does. Thus
the exchange and table lemmas apply to \(M_0\). In what follows all
components and exchanges refer to this matroid.

\medskip\noindent\emph{Setting aside pairs.}
In each cell choose a spanning tree of its exchange graph. For each
edge \(ef\) of these trees choose a pair \(S+e,S+f\) witnessing it
in \(M_0\), and reserve \(n^2\) copies of each member of the pair.
Even if the same basis turns up in two pairs, its copies are counted
separately. With \(c\) components the total number of reserved bases is
\[
 T=2n^2\sum_{i,C}(|B_i\cap C|-1)=2n^3(n-c)\le 2n^4.
\]
Let \(v\) be their sum of incidence vectors, put \(z=kw-v\) and
\(D=kn-T\). We have \(z\ge0\) and \(D>0\).

For \(A\subseteq E\) the remaining slack in the original rank
inequality is
\[
 D r_M(A)-z(A)
 = k\bigl(nr_M(A)-|A|\bigr)
   -\sum_{R\ {\rm reserved}}\bigl(r_M(A)-|R\cap A|\bigr).
\]
If \(nr_M(A)=|A|\), equality on that face holds throughout \(F\),
so every summand vanishes. Otherwise the first term is at least \(k\)
and the loss is at most \(nT\le 2n^5\). Hence \(z/D\in P(M)\).
It still maximizes the exposing functional by linearity, giving
\(z/D\in F\). Its colour sums are one.

\medskip\noindent\emph{Rounding.}
By matroid intersection and Carath\'eodory's theorem, write
\(z=\sum_{j=1}^s\lambda_j\mathbf 1_{R_j}\), where \(s\le n^2+1\),
the \(R_j\) are rainbow bases of \(M_0\), and the nonnegative coefficients
sum to \(D\). Set aside \(\lfloor\lambda_j\rfloor\) copies of each
\(R_j\). The remainder
\[
 u=\sum_j(\lambda_j-\lfloor\lambda_j\rfloor)\mathbf 1_{R_j}
\]
is integral and nonnegative. The sum \(d\) of the fractional parts
is an integer and \(d\le n^2\). Its cell totals \(u(B_i\cap C)\)
have margins \(d,d r(C)\). By Lemma~\ref{l:table} they are realized
by a sum \(u'\) of \(d\) rainbow basis vectors.

\medskip\noindent\emph{Removing the rounding error.}
In every cell \(u-u'\) sums to zero. Root its chosen tree and send
across each edge the imbalance of the subtree below it, towards the
subtree for a positive imbalance. The magnitude of each transfer is
at most \(d\), since the cell totals of \(u\) and \(u'\) agree and
are at most \(d\). A transfer of \(a\) units from \(e\) to \(f\)
is realized by replacing \(a\) of the reserved copies of \(S+e\)
by \(S+f\). We have \(a\le d\le n^2\), and each edge has its own
reserve. The total change to the reserve is \(u-u'\). Together
with the rounded bases and the \(d\) bases giving \(u'\), the new
reserve sums to \(kw\), as required.
\end{proof}

The tree corrections use a separate supply of bases for each edge.
A smaller reserve would reduce the multiplicity bound. At multiplicity
one a prescribed collection of exchanges may already use some element
twice, which prevents this argument from applying directly.

\par\medskip\begingroup\hyphenpenalty=10000\noindent\textbf{AI assistance.} GPT-series agents (OpenAI Codex) provided assistance. The author is responsible for the manuscript and accompanying code.\par\endgroup

\end{document}